\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.65in,textheight=8.55in,centering]{geometry}
\usepackage{url}
\usepackage[hidelinks,pdfauthor={Jouni Helminen},
 pdftitle={Exact Phase Ranks of Composite-Conductor Dirichlet Twist Families}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathcal T}
\newcommand{\e}{\mathrm e}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\A}{\mathcal A}
\newcommand{\one}{\mathbf 1}
\newcommand{\U}[1]{U_{#1}}

\newcommand{\bxi}{\overline\xi}
\newcommand{\argph}{\operatorname{ph}}

\numberwithin{equation}{section}
\title[Phase ranks of Dirichlet twists]{Exact Phase Ranks of Composite-Conductor\\ Dirichlet Twist Families}
\author{Jouni Helminen}
\address{Independent Researcher, Finland}
\date{December 28, 2026}
\thanks{The author used OpenAI's GPT-6.3 Astra for assistance with proofs, exposition and computational verification.}
\begin{document}

\begin{abstract}
We compute all rational relations modulo rational multiples of $\pi$ among
the arguments of the Gauss sums attached to the primitive representatives
of the powers of a Dirichlet character. At an odd prime of conductor
exponent $e$, write the local order as $D=p^{e-1}d$ with $d\mid p-1$.
For each distinct $D$ take the largest local contribution $\ph(d)/2$,
counted as zero for $d\le 2$, and sum over $D$. The prime $2$ contributes
zero. The maximum at fixed $D$ comes from a distribution identity for
the first periodic Bernoulli function. For order $m$ the sharp maximum
is $\lfloor(m-1)/2\rfloor$, attained precisely when every divisor of $m$
greater than two occurs tamely. The same relations hold for central
leading coefficients of coprime elliptic curve twists, at arbitrary
orders of vanishing. We also treat finite abelian character groups.
\end{abstract}
\maketitle

\section{The rank problem}

At prime conductor, the powers of a character of order eight give two
independent Gauss sum arguments modulo $\pi\Q$. At conductor $85$, an
order-eight character can give three. The extra direction comes from a
local character of order four. There is a second phenomenon at higher
prime powers. An order-twenty character at $25$ gives one direction, but
adding it to an order-twenty character at $41$ leaves the rank at four.
Both phenomena depend on using the same exponent at every prime.

Put $\T=\R/\pi\Q$ and write $\argph(z)=[\arg z]\in\T$ for $z\in\C^\times$.
This is a homomorphism into a $\Q$-vector space. On the unit circle
its kernel consists of the roots of unity. For a primitive Dirichlet
character $\xi$ of conductor $q$ set
\[
 \e(x)=\exp(2\pi i x),\qquad
 \tau(\xi)=\sum_{x\bmod q}\xi(x)\e(x/q),\qquad
 G(\xi)=\tau(\xi)/\sqrt q,
\]
using the positive square root. For the character of conductor one both
sums are defined to be one. We extend characters by zero on nonunits.

Fix a primitive $\chi$ of conductor $N=\prod_{p\mid N}p^{e_p}$ and
order $m$. For $j\in\Z/m\Z$, let $\xi_j$ be the unique primitive
character inducing $\chi^j$, and write $q_j$ for its conductor. Powers
are taken on the unit group. Our invariant is
\[
 R(\chi)=\dim_{\Q}\Span_{\Q}\{\theta_j:1\le j<m\},
 \qquad \theta_j=\argph(G(\xi_j)).
\]
This is also the torsion-free rank of the group generated by the
$G(\xi_j)$. Keeping modulus $25$ for the fifth power of an order-twenty
character gives zero by cancellation on each fibre modulo $5$.

Write $\chi_p$ for the local character at $p$. For odd $p\mid N$ put
\[
 D_p=\ord(\chi_p)=h_pd_p,\qquad
 h_p=p^{e_p-1},\qquad d_p\mid p-1,\qquad
 r(d)=\begin{cases}0&d\le2,\\ \ph(d)/2&d>2.\end{cases}
\]
The description of $D_p$ follows from primitivity, as proved below.
A local component is called tame here if $e_p=1$, wild if $e_p\ge2$.

\begin{theorem}[Local orders]\label{th:main}
For every primitive Dirichlet character,
\begin{equation}\label{eq:rank}
 \boxed{\displaystyle R(\chi)=
  \sum_{D}\ \max_{\substack{p\mid N,\ p\ \mathrm{odd}\\D_p=D}}r(d_p).}
\end{equation}
The sum is over full local orders occurring at odd primes. In particular,
for squarefree $N$,
\[
 R(\chi)=\tfrac12\sum_{\substack{d>2\\d\ \mathrm{a\ distinct\ local\ order}}}\ph(d).
\]
If $E/\Q$ has conductor $N_E$ coprime to $N$, then for each $j$
\begin{equation}\label{eq:transfer}
 \argph\bigl(L^*(E,\xi_j,1)\bigr)=\theta_j ,
\end{equation}
where $L^*$ denotes the first nonzero Taylor coefficient and the twist
has Dirichlet coefficients $a_n(E)\xi_j(n)$.
\end{theorem}

\begin{theorem}[Sharp maximum]\label{th:max}
For $m\ge3$, the maximum over primitive characters of order $m$ is
\[
 R_{\max}(m)=\sum_{\substack{D\mid m\\D>2}} r(D)
 =\left\lfloor\frac{m-1}{2}\right\rfloor.
\]
Equality holds if and only if each $D\mid m$ with $D>2$ occurs at a
tame prime. Infinitely many squarefree conductors achieve equality,
even after excluding any specified finite set of primes.
\end{theorem}

The extreme cases have a simple interpretation. Complex conjugation
imposes $\theta_{-j}=-\theta_j$ and kills the self-inverse indices.
At the maximum these are all the relations. At the other extreme every
power can have rational argument in units of $\pi$, even when $m$ is
large. Primitive characters of conductor $2^e$ alone provide examples.

\subsection*{Relation to earlier work}
The valuation calculation is the split-prime case of Stickelberger's
theorem \cite{St}. The norm and Davenport--Hasse relations, Yamamoto's
analysis of Hasse's conjecture \cite{Y} and work on sign ambiguities
such as Murray's \cite{Mu} concern multiplicative relations among
finite-field Gauss sums. Passing to arguments in $\T$ deliberately
discards every root-of-unity ambiguity. For the basic identities over
residue rings see Conrad \cite{Co}. For prime-power evaluations we use
as a point of comparison Ostergaard, Pigno and Pinner
\cite[Theorem~2.1]{OPP}, including the small exceptional moduli.
We prove the required consequence without an explicit choice of roots.

There is also an exact precedent for the linear algebra of distinct
periods. The odd-function spanning theorem of Celaya
\cite[Theorem~3.8]{Ce}, following Morrison--Stevens \cite{MS} and
Reid \cite{Re}, specializes to the basis used here. Indeed, identify a
cyclic group with its dual by $(k,j)\mapsto kj/m\bmod\Z$. Twice the
periodic Bernoulli function on this pairing, for $k=(m/D)a$, is our
row $F_D(aj)$. Selecting one $k$ from each nontrivial pair $\{k,-k\}$
gives exactly the dimension of the odd space. We give a direct proof
to exhibit the projection onto each exact additive order and its
determinant. For related cotangent determinants see
Wang, Chakraborty and Kanemitsu \cite{WCK}. The distribution relation
used below belongs to the classical theory of ordinary distributions
\cite{Ku,Da}.

Our question is which of these basis directions are tested by the
\emph{simultaneous} primitive reductions of one power family. We
identify the local subspaces, including the averages forced by wild
ramification, and determine their sum and its extremizers. The
conductor-$85$ calculation appeared in an earlier manuscript
\cite{He}. We make no priority claim for the one-prime rank, the
Bernoulli basis, or the functional equation.

\section{From arguments to finite valuations}\label{sec:val}

We first record why finite places suffice, and why they can be
examined one rational prime at a time. Write $\U q=(\Z/q\Z)^\times$.

\begin{lemma}\label{lem:basic}
For primitive $\xi$ modulo $q>1$ and every integer $n$,
\[
 \sum_{x\bmod q}\xi(x)\e(nx/q)=\overline{\xi}(n)\tau(\xi),
 \qquad |\tau(\xi)|^2=q,\qquad
 \tau(\xi)\tau(\overline\xi)=\xi(-1)q .
\]
Every conjugate of $G(\xi)$ has modulus one. Its finite valuations
vanish away from primes dividing $q$.
\end{lemma}
\begin{proof}
For a unit $n$ substitute $nx$ for $x$. Otherwise put $g=(n,q)>1$.
Reduction $\U q\to U_{q/g}$ is onto by the Chinese remainder theorem.
Primitivity gives a unit $u\equiv1\bmod q/g$ with $\xi(u)\ne1$.
Multiplication by $u$ leaves the exponential unchanged and forces
the sum to vanish. Parseval on $\Z/q\Z$ now gives
$\ph(q)|\tau(\xi)|^2=q\ph(q)$. Conjugating the defining sum and
negating $x$ gives the product formula.

An embedding replaces $\xi$ by a coprime power on its image and the
additive character by another primitive one. The kernel of the
multiplicative character is unchanged, so the absolute value assertion
applies again. Either image of $\sqrt q$ has the same modulus.
Finally both unnormalized sums in the product formula are algebraic
integers. Away from $q$ they and $\sqrt q$ are units.
\end{proof}

Let $K$ be a number field containing all global and local sums,
their character values, additive roots and normalizing square roots.
We may enlarge it freely. For a finite place $v$ above $p$ normalize
$v(p)=1$, so its values on $K^\times$ are rational.

\begin{proposition}[Relation test]\label{prop:test}
For any $c_j\in\Q$,
\begin{equation}\label{eq:test}
 \sum_j c_j\theta_j=0
 \quad\Longleftrightarrow\quad
 \sum_j c_j v(G(\xi_j))=0\quad\text{for every finite }v.
\end{equation}
Consequently $R(\chi)$ is the rational row rank of this valuation
matrix.
\end{proposition}
\begin{proof}
Clear denominators and put $z=\prod_jG(\xi_j)^{c_j}$ with integral
exponents. As $|z|=1$, the left side says that $z$ is a root of unity.
The right side says that $z$ is a unit in the ring of integers of $K$.
Every conjugate has modulus one by Lemma~\ref{lem:basic}. Kronecker's
theorem thus applies. For a direct proof, observe that the monic
polynomials $\prod_{\sigma:K\hookrightarrow\C}(X-\sigma(z)^n)$ for
$n\ge1$ have integral coefficients bounded by the corresponding
binomial coefficients. Their roots form a finite set, so two powers
of $z$ coincide. The converse is immediate. Only finitely many rows
are nonzero, and the kernel dimension gives the rank assertion.
\end{proof}

If $\alpha,\beta$ are primitive of coprime conductors $u,w$, respectively,
their product is primitive modulo $uw$, since descent at any prime
would force local descent of the corresponding factor. Splitting the
additive character by the Chinese remainder theorem gives
\begin{equation}\label{eq:crt}
 G(\alpha\beta)=\alpha(w)\beta(u)G(\alpha)G(\beta).
\end{equation}
Indeed the additive multipliers are $w^{-1}\bmod u$ and $u^{-1}\bmod w$.
The conductor $q_j$ is the product of the conductors of the local
primitive representatives of $\chi_p^j$, with trivial factors omitted.
Thus at $v\mid p$ only the representative at $p$ can contribute.
No independence of the global cyclotomic fields is required. Every
place of a local sum field extends to $K$, and restriction preserves
our normalization even at ramified primes.

\section{Prime powers and primitive descent}\label{sec:local}

\begin{lemma}[Prime-power normalization]\label{lem:pure}
For any prime $p$, if $\eta$ is primitive of conductor $p^e$ with
$e\ge2$, then $G(\eta)$ is a root of unity.
\end{lemma}
\begin{proof}
Suppose first that $\eta$ has $p$-power order. Its order divides
$p^{e-1}$ by the order of the unit group. Both $\tau(\eta)$ and its
complex conjugate belong to $K_0=\Q(\zeta_{p^e})$, where
$\zeta_n=\e(1/n)$. There is a unique prime above $p$ by total
ramification (equivalently, $\Phi_{p^e}(1+X)$ is Eisenstein at $p$).
Conjugation preserves that prime. Since
$\tau(\eta)\overline{\tau(\eta)}=p^e$, the two valuations there
are both $e/2$. Hence $\tau(\eta)^2/p^e$ is a unit at this prime and,
by Lemma~\ref{lem:basic}, at every other finite prime. Its conjugates
have modulus one. Kronecker's argument proves the assertion for
$G(\eta)^2$ and hence for $G(\eta)$. This already covers $p=2$.

For odd $p$, factor $\eta=\lambda\rho$ into its prime-to-$p$ and
$p$-primary parts. The kernel of reduction to $\U p$ is a $p$-group,
so $\lambda$ factors modulo $p$. On
$H=1+p^{e-1}\Z/p^e\Z$ we have
$\rho(1+t p^{e-1})=\e(ct/p)$ with $p\nmid c$ because the group law is
addition in $t$ and primitivity forces nontriviality. In particular
$\rho$ itself is primitive. Summing over the coset $xH$ multiplies
the summand at $x$ by
\[
 \sum_{t\bmod p}\e((c+x)t/p)=p\,\one_{x\equiv-c\bmod p}.
\]
This applies to both $\eta$ and $\rho$. The surviving cosets have a
common value of $\lambda$, so $\tau(\eta)=\lambda(-c)\tau(\rho)$.
The first case finishes the proof.
\end{proof}

The removal of $\lambda$ matters. Adjoining its values to the
$p$-power cyclotomic field can introduce several primes over $p$,
and complex conjugation need no longer fix each one.

\subsection*{The dyadic factor}
There is no primitive character of conductor $2$. At $4$ the unique
primitive character has $G=i$. For $e\ge3$ one has
\[
 U_{2^e}=\langle-1\rangle\times\langle5\rangle
 \simeq C_2\times C_{2^{e-2}} .
\]
Indeed $v_2(5^{2^t}-1)=t+2$ for $t\ge0$ by repeated squaring, since
$5^{2^t}+1$ has valuation one. Thus $5$ generates precisely the
units congruent to one modulo four. A character taking $5$ to
$\zeta_{2^{e-2}}^a$ is primitive exactly when $a$ is odd, since
$5^{2^{e-3}}$ generates the kernel of reduction by one level.
Either sign on $-1$ is possible. Every power reduces to conductor
one or to $2^f$ with $f\ge2$. Lemma~\ref{lem:pure} applies in the
latter case. In particular, $2$ can affect $m$ without supplying a row.

\subsection*{Odd local orders}
For odd $p$ the principal units modulo $p^e$ form a cyclic group of
order $p^{e-1}$ generated by $1+p$. This follows by induction from
$v_p((1+p)^{p^t}-1)=t+1$ using the binomial expansion. The complementary
factor is cyclic of order $p-1$ by reduction to $\mathbb F_p^\times$
and the primary decomposition of a finite abelian group.
If $e\ge2$, primitivity means nontriviality on the unique subgroup
of order $p$ in the principal units. Hence the restriction has full
order $h=p^{e-1}$. For $e=1$ put $h=1$. The complementary character
$\lambda$ has order $d\mid p-1$, proving $D=hd$.

After taking the $j$th power the principal-unit order is $h/(h,j)$.
If this equals $p^s>1$, the conductor is $p^{s+1}$, since the kernel
on the cyclic principal units has index $p^s$ and is exactly the
kernel of reduction to level $s+1$. Its normalized sum is torsion.
If $h\mid j$, write $j=hk$. The remaining character is $\lambda^k$
because $h\equiv1\bmod d$. Its conductor is $p$ unless $d\mid k$,
in which case the local factor disappears altogether.

\section{The valuation rows}\label{sec:rows}

For $d\ge1$ define the odd periodic function
\[
 F_d(t)=\begin{cases}
  2\{t/d\}-1&d\nmid t,\\
  0&d\mid t .
 \end{cases}
\]
Thus $F_1=F_2=0$. The value at a multiple of $d$ accounts for removal
of a trivial local character.

\begin{lemma}[Split Stickelberger calculation]\label{lem:stick}
Let $\lambda$ be a character of order $d>1$ modulo an odd prime $p$.
Use the primitive representative of each power, denoted by
$\lambda^{[k]}$. As $v$ runs through places above $p$, the rows
$k\mapsto 2v(G(\lambda^{[k]}))$ are precisely
\[
 k\longmapsto F_d(ak),\qquad a\in\U d,
\]
with possible repetitions.
\end{lemma}
\begin{proof}
Work first in $\Q(\zeta_d,\zeta_p)$. Since $d\mid p-1$, $p$ splits
completely in $\Q(\zeta_d)$, with reductions of $\zeta_d$ running
over the primitive $d$th roots in $\mathbb F_p$. This also follows
by factoring $\Phi_d$ modulo $p$, where the roots are simple. At any
such place the reduction of $\lambda(x)$ is
$x^{-(p-1)a/d}$ for some $a\in\U d$, and every $a$ occurs, as seen by
evaluating at a generator of $\mathbb F_p^\times$. One choice of $a$
works simultaneously for every $k$.

For $d\nmid k$ let $n=(p-1)\{ak/d\}$, so $1\le n\le p-2$. Set
$\varpi=\zeta_p-1$, of valuation $1/(p-1)$. Expand
\[
 \tau(\lambda^k)=\sum_{t=0}^{p-1}A_t\varpi^t,\qquad
 A_t=\sum_{x=1}^{p-1}\lambda(x)^k\binom{x}{t}.
\]
Modulo the chosen prime the coefficient is the sum of
$x^{-n}\binom{x}{t}$ over $\mathbb F_p^\times$. Sums of powers
vanish unless the exponent is divisible by $p-1$. For $t<n$ this
gives zero, and for $t=n$ it gives $-1/n!$. Crucially the $A_t$
belong to the split field $\Q(\zeta_d)$, so the vanishing reductions
give valuations at least one. The unique term of least valuation is
therefore the $n$th. Subtracting $1/2$ from $n/(p-1)$ and doubling
gives the desired row. At $d\mid k$ the representative has conductor
one. Extension of places to $K$ gives the same rows.
\end{proof}

For $D=hd\mid m$ and $a\in\U d$ put
\begin{equation}\label{eq:w}
 W_{h,d,a}(j)=
 \begin{cases} F_d(aj/h)&h\mid j,\\0&h\nmid j.\end{cases}
\end{equation}
This is well defined modulo $D$. Sections~\ref{sec:val}--\ref{sec:local}
and Lemma~\ref{lem:stick} yield the equivalence
\begin{equation}\label{eq:kernel}
 \sum_{j=1}^{m-1}c_j\theta_j=0
 \quad\Longleftrightarrow\quad
 \sum_{j=1}^{m-1}c_jW_{h_p,d_p,a}(j)=0
 \quad(p\mid N\text{ odd},\ a\in U_{d_p}).
\end{equation}
For $d_p=1$ the zero row is understood. Adding the zero column $j=0$
allows us to work on the full cyclic group. The matrices here record
relations among columns. Identical row spaces at two primes impose
identical conditions on the exponents of a multiplicative relation,
even though the corresponding local sums live at different primes.

\section{Separating the periods}\label{sec:period}

For $D\mid m$ let $V_D$ be the rational span on $\Z/m\Z$ of the rows
$j\mapsto F_D(aj)$ for $a\in U_D$. Denote by $A_D$ the representatives
$1\le a<D/2$ relatively prime to $D$. For $D>2$ these select one
unit from each pair of opposite units.

\begin{proposition}[Bernoulli basis]\label{prop:basis}
The space of rational odd functions on $\Z/m\Z$ is
$\bigoplus_{D\mid m} V_D$, and $\dim V_D=r(D)$. The rows indexed by
$A_D$ form a basis of $V_D$.
\end{proposition}
\begin{proof}
We work over $\C$ since scalar extension preserves rational matrix
rank. Use the unnormalized transform
$\widehat f(k)=\sum_{j\bmod D}f(j)\e(-kj/D)$. For $k\not\equiv0\bmod D$
and $z=\e(-k/D)$, differentiating the geometric sum gives
$\sum_{j=1}^{D-1}jz^j=-D/(1-z)$. Consequently
\begin{equation}\label{eq:cot}
 \widehat F_D(k)=1-\frac{2}{1-z}
 =i\cot(\pi k/D),\qquad \widehat F_D(0)=0.
\end{equation}
Dilation by $a$ replaces $k$ by $ka^{-1}$. On $\Z/m\Z$ the transform
of a repeated period $D$ vanishes off the multiples of $m/D$, and at
$(m/D)k$ it is $m/D$ times the transform above. The frequencies of
exact order $D$ correspond to $k\in U_D$.

For $D>2$ the resulting matrix, apart from a nonzero scalar, is
$C_{k,a}=\cot(\pi ka^{-1}/D)$ on $U_D$, where residues can be lifted
arbitrarily. Its eigenvector $(\psi(a))_a$ for a multiplicative
character $\psi$ has eigenvalue
\[
 \sum_{u\in U_D}\overline{\psi}(u)\cot(\pi u/D)
 =\begin{cases}
 0&\psi(-1)=1,\\
 (2D/\pi)L(1,\overline{\psi})&\psi(-1)=-1 .
 \end{cases}
\]
For the second equality, take the symmetric partial fractions of
$\pi\cot(\pi x)$ at $x=u/D$, and sum over the finitely many unit
classes $1\le u<D$. The resulting denominators $u+nD$ cover both
signs. Oddness makes the two half sums equal, and replacing the
endpoints by symmetric integer cutoffs costs $O_D(1/T)$ after $T$
periods. The series at one converges by bounded character sums.
Every odd character is nonprincipal. If $\psi$ is induced by $\psi^*$
of conductor $f$, then
\[
 L(1,\psi)=L(1,\psi^*)\!
 \prod_{\substack{\ell\mid D,\ \ell\ \mathrm{prime}\\\ell\nmid f}}
       (1-\psi^*(\ell)/\ell)\ne0
\]
by Dirichlet nonvanishing \cite{DaV} and the strict inequality
$1/\ell<1$. In particular imprimitive odd characters lose no rank.

The multiplicative characters are a basis, with $\ph(D)/2$ odd
members since $-1$ has order two. Thus projection onto exact order
$D$ already has rank $r(D)$. Opposite rows are negatives, so the
projection is injective on $V_D$. In a relation among these spaces
choose a maximal $D$ under divisibility with nonzero component.
Only periods divisible by $D$ can contribute to its exact-order
frequencies. Injectivity gives a contradiction. Finally
\[
 \sum_{D\mid m}r(D)=\tfrac12(m-1-\one_{2\mid m})
\]
by $\sum_{D\mid m}\ph(D)=m$. This counts the pairs of non-self-inverse
residues, hence the dimension of the odd space.
\end{proof}

It is important to project onto primitive \emph{additive frequencies}.
Restricting the original columns to unit exponents can lose rank.
For instance $F_8(j)$ and $F_8(3j)$ are distinct, but a general
period system at $m=8$ has three independent rows and only two unit
pairs on which to test them.

\begin{corollary}[Determinant normalization]\label{cor:det}
Let $s=\lfloor(m-1)/2\rfloor$, and form the square integral matrix
$B_m=(D F_D(aj))_{(D,a),j}$ for $D\mid m$, $D>2$, $a\in A_D$ and
$1\le j\le s$. Then
\[
 |\det B_m|=m^{s/2}
 \prod_{\substack{D\mid m\\D>2}}
 \prod_{\substack{\psi\bmod D\\\psi(-1)=-1}}
 \frac{D}{\pi}|L(1,\psi)|.
\]
\end{corollary}
\begin{proof}
Extend each row oddly and take its unnormalized transform on $\Z/m\Z$,
keeping one frequency per opposite pair. This map on $s$ coordinates
has determinant of modulus $m^{s/2}$ by Parseval, since odd extension
doubles the squared norm on both sides. Order rows and frequencies
by increasing divisor. The transformed matrix is block triangular,
with diagonal blocks $im$ times the transpose of $C$ restricted to
$k,a\in A_D$. On odd vectors the full operator $C$ acts in these
coordinates by twice the restricted matrix, by pairing $a$ and $-a$.
Its odd eigenvalues were computed above. Taking absolute determinants
and dividing by $m^{s/2}$ gives the formula.
\end{proof}

\section{Wild overlap and the rank formula}\label{sec:wild}

\begin{lemma}[Distribution over unit lifts]\label{lem:dist}
Let $h=p^t$ with $p$ an odd prime, $t\ge1$, $d\mid p-1$ and
$a\in U_d$. For every integer $j$,
\begin{equation}\label{eq:dist}
 \boxed{\displaystyle
 W_{h,d,a}(j)=\frac1{\ph(h)}
 \sum_{\substack{b\in U_{hd}\\b\equiv a\bmod d}} F_{hd}(bj).}
\end{equation}
\end{lemma}
\begin{proof}
Write $B(x)=2\{x\}-1$ off the integers and $B(x)=0$ on them.
For any positive integer $L$,
\[
 \sum_{u=0}^{L-1}B(x+u/L)=B(Lx).
\]
The fractional parts on the left are $(\{Lx\}+u)/L$ in some order.
When $Lx$ is integral, the correction at zero adds one on both sides
of the usual sawtooth calculation.

First include all lifts $a+du$ with $u\bmod h$. Put $g=(h,j)$.
The increments $uj/h$ modulo one run through the multiples of $g/h$
with multiplicity $g$. The sum is therefore
\[
 \sum_{u\bmod h}B\left(\frac{aj}{hd}+\frac{uj}{h}\right)
 =g B\left(\frac{aj}{gd}\right)=g F_d(aj/g).
\]
The excluded lifts are exactly $b=pb'$ with $b'\bmod (h/p)d$
and $b'\equiv a\bmod d$, since $p\equiv1\bmod d$. Their sum is
$g'F_d(aj/g')$ with $g'=(h/p,j)$. If $h\nmid j$, then $g'=g$
and subtraction gives zero. If $j=hk$, subtraction gives
\[
 hF_d(ak)-(h/p)F_d(apk)=\ph(h)F_d(ak).
\]
The number of unit lifts is $\ph(h)$ by coprimality. This proves
\eqref{eq:dist}, including $d=1,2$ and the zero residue.
\end{proof}

\begin{proposition}\label{prop:fibre}
For $D=hd$, the span of the wild rows has dimension $r(d)$ and is
a proper subspace of $V_D$. In the presentation of $V_D$ by odd
coefficient functions on $U_D$, it consists exactly of the functions
constant on fibres of $U_D\to U_d$.
\end{proposition}
\begin{proof}
Restriction to $j=hk$ recovers the full period-$d$ system, while all
other coordinates vanish. This gives the dimension. The map
$c\mapsto\sum_{b\in U_D}c(b)F_D(b\,\cdot)$ is an isomorphism on odd
coefficients by Proposition~\ref{prop:basis}, since pairing opposite
units multiplies the chosen basis coefficients by two. By
\eqref{eq:dist} the wild rows correspond to scalar multiples of the
differences of the indicators of opposite fibres. These span exactly
the stated space. For $d>2$ use $\ph(D)=\ph(h)\ph(d)$ and
$\ph(h)\ge2$. For $d\le2$ use $D\ge3$ and $r(d)=0$.
\end{proof}

\begin{proof}[Proof of the rank assertion of Theorem~\ref{th:main}]
At a fixed full order $D$ a tame prime supplies all of $V_D$.
If a wild prime $p$ occurs, it is the largest prime divisor of $D$,
since every prime divisor of $d_p$ is smaller than $p$. Thus two
different odd wild primes cannot occur at this $D$. If a tame prime
is present it absorbs the wild rows by Proposition~\ref{prop:fibre}.
Otherwise the sole wild prime contributes $r(d_p)$. This gives
precisely the maximum in \eqref{eq:rank}. Distinct $D$ contribute
independently by Proposition~\ref{prop:basis}, and \eqref{eq:kernel}
identifies the result with the phase rank. At squarefree conductor
all local factors are tame, since a factor of conductor two is
impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:max}]
All local orders divide $m$. Each $D>2$ can contribute at most $r(D)$,
and equality there requires a tame component by strict containment.
The dimension count in Proposition~\ref{prop:basis} gives the bound
and the equality criterion. For each $D\mid m$, $D>2$, choose a distinct
prime $p_D\equiv1\bmod D$ outside the excluded set, using Dirichlet's
theorem on primes in arithmetic progressions \cite{DaV}. On a generator
modulo $p_D$ prescribe the value $\zeta_D$. The product is primitive
at the product conductor, since every component is nontrivial. Its
order is $m$ because the list includes $m$. Varying $p_m$ gives
infinitely many conductors.
\end{proof}

Thus the least possible number of distinct prime factors at maximum
rank is $\#\{D\mid m:D>2\}$. Moreover, the gain relative to one tame
prime of order $m$ is
\[
 \frac{R_{\max}(m)}{\ph(m)/2}
 =\frac{m-1-\one_{2\mid m}}{\ph(m)}\sim\frac{m}{\ph(m)} .
\]
For $m=\prod_{p\le x}p$ the latter ratio tends to infinity. To see this, expand
$\prod_{p\le x}(1-1/p)^{-1}$ as a sum of reciprocals and retain the
terms up to $x$. This argument requires no estimate for primes in
short intervals.

\section{Central leading terms of elliptic curve twists}\label{sec:twist}

We give the transformation calculation to fix the sign and the
choice between a character and its conjugate. Let $M=N_E$. By
modularity \cite{BCDT}, $E$ corresponds to a normalized newform
$f(z)=\sum_{n\ge1}a_n(E)\e(nz)$ of weight two, level $M$ and trivial
nebentypus, with real coefficients. For a primitive $\xi$ of conductor
$q$ coprime to $M$, put
\[
 f_\xi(z)=\sum_{n\ge1}a_n(E)\xi(n)\e(nz),\quad
 L_\xi(s)=\sum_{n\ge1}a_n(E)\xi(n)n^{-s},\quad
 A=\frac{q\sqrt M}{2\pi}.
\]
The Dirichlet series is initially taken in a right half-plane.
This is the one-dimensional Artin twist in the convention that an
unramified eigenvalue at $\ell$ is multiplied by $\xi(\ell)$.
At $\ell\mid q$ the curve has good reduction, so its unramified
two-dimensional representation twisted by a ramified scalar has
zero inertia invariants and local Euler factor one. At $\ell\mid M$
the character is unramified and the existing invariant space is
twisted by that scalar. Thus the displayed series uses the full
Euler factors of the twist, also at bad primes.

\begin{proposition}\label{prop:fe}
With $\eps(E)$ the untwisted sign, the completed function
$\Lambda_\xi(s)=A^s\Gamma(s)L_\xi(s)$ is entire and satisfies
\begin{equation}\label{eq:fe}
 \Lambda_\xi(s)=\eps(E,\xi)\Lambda_{\bxi}(2-s),\qquad
 \eps(E,\xi)=\eps(E)\xi(M)\frac{\tau(\xi)^2}{q}.
\end{equation}
\end{proposition}
\begin{proof}
Use the weight-two right action
$f|g(z)=\det(g)(cz+d)^{-2} f(gz)$ for real matrices of positive
determinant with bottom row $(c,d)$. Put
\[
 T_x=\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad
 W_L=\begin{pmatrix}0&-1\\L&0\end{pmatrix}.
\]
By the Fricke eigenvalue theorem for newforms \cite{AL},
$f|W_M=w f$ with $w=\pm1$. The weight-two Mellin transform gives
$\eps(E)=-w$, also seen below by setting $q=1$. For $q>1$,
Lemma~\ref{lem:basic} gives
\[
 f_\xi=\tau(\bxi)^{-1}\sum_{a\in U_q}\bxi(a)\, f|T_{a/q}.
\]
For each $a$ choose $b$ with $aMb\equiv-1\bmod q$, possible because
$(M,q)=1$. Direct multiplication gives
\[
 T_{a/q} W_{Mq^2}=
 q\begin{pmatrix}(1+aMb)/q&a\\Mb&q\end{pmatrix}W_M T_{b/q}.
\]
The middle integral matrix has determinant one and lies in
$\Gamma_0(M)$. Scalar matrices act trivially. As $b$ permutes $U_q$,
$\bxi(a)=\xi(-M)\xi(b)$, and consequently
\begin{align*}
 f_\xi|W_{Mq^2}
 &=w\,\xi(-M)\frac{\tau(\xi)}{\tau(\bxi)}f_{\bxi}\\
 &=w\,\xi(M)\frac{\tau(\xi)^2}{q}f_{\bxi}.
\end{align*}
Here $\tau(\xi)\tau(\bxi)=\xi(-1)q$ cancels the apparent extra
parity factor. The formula also holds for $q=1$.

Set $L=Mq^2$ and $H_\xi(y)=f_\xi(iy/\sqrt L)$. Evaluation at this
point gives
\[
 H_\xi(1/y)=-y^2 w\,\xi(M)\frac{\tau(\xi)^2}{q}H_{\bxi}(y).
\]
Exponential decay at infinity and this identity at zero make
$\int_0^\infty H_\xi(y)y^s\,dy/y$ entire, by local uniform convergence.
Termwise integration for $\Re s$ sufficiently large gives
$\Lambda_\xi(s)$. Substitution $y\mapsto1/y$ proves \eqref{eq:fe}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:transfer}]
The first Dirichlet coefficient is one, so $L_\xi$ is not identically
zero. Write $L_\xi(1+t)=c\,t^\nu+O(t^{\nu+1})$ with $c\ne0$.
Reality of $a_n(E)$ gives $L_{\bxi}(s)=\overline{L_\xi(\bar s)}$
by continuation. Since $A\Gamma(1)>0$, comparison of the first
nonzero coefficients in \eqref{eq:fe} gives
\begin{equation}\label{eq:square}
 \left(\frac{c}{|c|}\right)^2=\frac{c}{\bar c}
 =(-1)^\nu\eps(E)\xi(M)G(\xi)^2 .
\end{equation}
The factor before $G(\xi)^2$ is a root of unity. Multiplication by
two is injective on $\T$, hence $\argph(c)=\argph(G(\xi))$. Apply
this with $\xi=\xi_j$ and $q=q_j\mid N$, so $(q_j,M)=1$ throughout.
\end{proof}

For a quadratic $\xi$, $\tau(\xi)^2=\xi(-1)q$, giving the familiar
sign $\eps(E)\xi(-M)$. For general $\xi$, the factor $\xi(-M)$
belongs with the \emph{ratio} of Gauss sums in the proof.
The argument determines neither the sign of a chosen square root
nor the order of vanishing. No nonvanishing conjecture is used.
If a power becomes unramified at a prime of $N$, its Euler factor
must be restored. Leaving it out can introduce a phase that
\eqref{eq:square} does not measure.

\section{Three explicit conductors}\label{sec:examples}

In each example the prescription $(p^e,g,D)$ sends the indicated
generator $g$ of $U_{p^e}$ to $\zeta_D$. The matrices use the
integral normalization of Corollary~\ref{cor:det}.

\begin{example}[Two periods at conductor $85$]
Take $(5,2,4)$ and $(17,3,8)$. The order is eight. On columns
$j=1,2,3$ the rows $(D,a)=(4,1),(8,1),(8,3)$ give
\[
 B_8=\begin{pmatrix}
 -2&0&2\\-6&-4&-2\\-2&4&-6
 \end{pmatrix},\qquad \det B_8=-128 .
\]
The rank is three, exceeding the single-prime value $\ph(8)/2=2$.
Replacing the order-four component by another order-eight component
at a suitable prime would repeat $V_8$ and leave rank two.
\end{example}

\begin{example}[All five directions at order twelve]
Use $(7,3,3)$, $(5,2,4)$, $(19,2,6)$ and $(13,2,12)$. The
squarefree conductor is $8645$. In increasing order of $D$, with
$a=1,5$ at $D=12$, the first five powers give
\[
 B_{12}=\begin{pmatrix}
 -1&1&0&-1&1\\
 -2&0&2&0&-2\\
 -4&-2&0&2&4\\
 -10&-8&-6&-4&-2\\
 -2&8&-6&4&-10
 \end{pmatrix},\qquad \det B_{12}=-6912 .
\]
The first five phases are independent. The sixth vanishes in $\T$
and the last five are their negatives in reverse order. Already the
third power has lost the factor at $7$, illustrating the need for
primitive reduction.
\end{example}

\begin{example}[The collision at order twenty]
Use $(25,2,20)$ and $(41,6,20)$. At $25$ the fifth power descends
to order four modulo $5$, while powers with $5\nmid j$ still have
conductor $25$. The wild row for $a=1$ is supported on $5,15\bmod20$,
where its values are $-1/2,1/2$. Explicitly
\[
 4W_{5,4,1}(j)=F_{20}(j)+F_{20}(9j)+F_{20}(13j)+F_{20}(17j).
\]
Since $13\equiv-7$ and $17\equiv-3\bmod20$, this is already in the
span of the four rows at $41$. The separate ranks are one and four,
and the rank at $1025$ is four. A tame component of order four
instead of twenty at the second prime would supply $V_4$, independent
of this wild row in $V_{20}$.
\end{example}

\section{Finite abelian families}\label{sec:abelian}

The period label has an intrinsic description which permits more
than one generating character. Let $\A$ be a finite group of Dirichlet
characters, viewed on the units of their common least modulus $N$.
Use primitive representatives for every member. Put
$\A^\vee=\operatorname{Hom}(\A,\Q/\Z)$, identifying $\Q/\Z$ with
roots of unity via $\e$. For each odd $p\mid N$, let $H_p\le\A^\vee$
be the image of $U_{p^{e_p}}$ under evaluation on local characters.
This is cyclic, and a generator of the unit group gives a generator
$y_p$ of $H_p$. Put $D_p=|H_p|=h_pd_p$ as before. Indeed, some member
has local conductor $p^{e_p}$ by minimality of $N$, so the image on
principal units has order $h_p$. Here $\A[2]$ denotes the kernel of
multiplication by two.

\begin{theorem}\label{th:abelian}
The phase rank of the entire family is
\[
 \sum_{H\in\{H_p:\ p\mid N,\ p\ \mathrm{odd}\}}
       \max_{p:\,H_p=H}r(d_p).
\]
The sharp maximum for a given abstract group $\A$ is
$(|\A|-|\A[2]|)/2$. It is attained precisely when every cyclic
subgroup of $\A^\vee$ of order greater than two occurs tamely.
The same statements hold for twists of $E$ if $(N,N_E)=1$.
\end{theorem}
\begin{proof}
For $y\in\A^\vee$ of order $D$ write $y(\alpha)=j_y(\alpha)/D$
modulo one. The map $j_y:\A\to\Z/D\Z$ is onto. Define $V_{\langle
y\rangle}$ by pulling back the period-$D$ rows along $j_y$. Changing
the generator only permutes the rows. A character frequency in this
pullback belongs to $\langle y\rangle$, by expansion on $\Z/D\Z$.
Projection onto the generators of $\langle y\rangle$ is injective on
this space by the exact-order calculation in Proposition~\ref{prop:basis}.
In a linear relation choose a maximal subgroup under inclusion with
nonzero component and project onto its generators. This proves directness
even for distinct subgroups of the same size.

At $p$ choose the local character sending the chosen unit generator
to $\zeta_{D_p}$. It is primitive by the principal-unit order, and
every local component is its $j_{y_p}(\alpha)$th power. Thus
\eqref{eq:w} pulls back along the same map. The distribution and
largest-prime arguments apply within each $H_p$, proving the rank
formula. Counting generators in the dual group gives the asserted
upper bound since $|\A^\vee[2]|=|\A[2]|$ by cyclic decomposition.
Strict containment gives the criterion.

For realization choose one generator $y$ of every nontrivial cyclic
subgroup of the dual, including those of order two. Choose distinct
odd primes $p_y\equiv1\bmod\ord(y)$ avoiding any prescribed finite
set. For $\alpha\in\A$ prescribe the value $\e(y(\alpha))$ on a
generator at $p_y$. This homomorphism into a group of Dirichlet
characters is injective because the selected $y$ generate the dual
and characters separate points. Every selected prime occurs in the
least common conductor. This realizes the bound at squarefree level.
Equation~\eqref{eq:transfer} applies member by member.
\end{proof}

For example two independent cubic characters at distinct primes
give a group $C_3\times C_3$ of phase rank two. Their two local
subgroups are distinct lines in the dual plane. Using all four lines
gives rank four. Thus grouping by the integer $D$ alone is specific
to a cyclic family, whose dual has a unique subgroup of each possible
order.

\subsection*{Finite checks}
The accompanying \texttt{verify\_paper.py} computes exact integer
matrix ranks with FLINT for $3\le m\le128$ and checks the three
examples. It tests \eqref{eq:dist} for all $241$ triples $(p,h,d)$
with odd $p$, $h=p^t$, $t\ge1$, $d\mid p-1$ and $hd\le512$,
for every unit $a$ and residue $j$. For the primitive characters
modulo $4,8,16,32$ and $9,25,27,49$ it constructs the defining sum
as a polynomial in a common primitive $n$th root and checks
$\tau^2=qX^k\bmod\Phi_n(X)$ for some $k$. It also checks the Fricke
reindexing and parity cancellation for six characters and the ranks
of the two cubic examples above. No proof depends on these calculations.

\end{document}